\documentclass[10pt]{amsart}
\usepackage{amssymb,booktabs,microtype}
\usepackage[margin=1.06in]{geometry}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{observation}[theorem]{Observation}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}

\title[Two conjectures on the Colin de Verdi\`ere invariant]{An eleven-vertex counterexample to two conjectures\\ on the Colin de Verdi\`ere invariant}
\author{Zhichen Zhou}
\address{Department of Mathematics, Stockholm University}
\email{zhichen.zhou@math.su.se}
\date{\today}
\begin{document}
\begin{abstract}
We disprove two conjectures by showing that Graham's eleven-vertex obstruction to $4$-flatness has Colin de Verdi\`ere invariant $\mu=5$ and even-map parameter $\sigma=6$. We give a hybrid verification using Lean and C++.
\end{abstract}
\maketitle
\section{Introduction}
The Colin de Verdi\`ere invariant $\mu$ characterises planarity at
threshold three and linkless embeddability at threshold four
\cite[Theorem 1.4]{HLS}. Two conjectures propose topological
characterisations at threshold five.

For a finite simple graph $G$, form $X(G)$ by attaching a separate disk
along each simple cycle. The graph is \emph{$4$-flat} if $X(G)$ admits
a piecewise linear embedding in $\R^4$. Van der Holst conjectured that
$4$-flatness is equivalent to $\mu(G)\le5$ \cite[Conjecture 1.4]{GW}.

The second characterisation allows intersections. The even-map parameter
$\sigma$ of van der Holst and Pendavingh satisfies $\sigma(G)\le5$
precisely when $X(G)$ admits a general position piecewise linear map
to $\R^4$ under which the disks of any two vertex-disjoint cycles
intersect an even number of times \cite[Appendix B.1]{KT}.
Van der Holst and Pendavingh conjectured that $\sigma(G)\le5$ is
equivalent to $\mu(G)\le5$ \cite[\S1, discussion of Conjecture 43]{KT}.
An embedding has no such intersections, and Kalu\v za and Tancer
proved $\mu\le\sigma$ \cite[Theorem 1]{KT}. Thus
\[
 G\text{ is }4\text{-flat}\quad\Longrightarrow\quad
 \sigma(G)\le5\quad\Longrightarrow\quad\mu(G)\le5.
\]
We disprove both conjectures. The same graph satisfies $\mu\le5$ but fails both topological conditions.

\begin{theorem}\label{main}
Let $H$ have vertex set $\Z/11\Z$, with $x\sim y$ if and only if
$x-y\in\{\pm4,\pm5\}$. Then
\[
 \mu(H)=5,\qquad \sigma(H)=6,\qquad H\text{ is not }4\text{-flat}.
\]
\end{theorem}

Graham proved that $H$ is an excluded minor for $4$-flatness
\cite[Theorem 1 and \S1]{G}. The key step here is an upper bound on
the nullity of a matrix with the prescribed signs and one negative
eigenvalue. The bound holds even without the Strong Arnold Property.

Write $C_n(1,s)$ for the graph on $\Z/n\Z$ with steps $\pm1,\pm s$.
Multiplication by $3$ identifies $H$ with $C_{11}(1,4)$.
An \emph{excluded minor} for a property fails the property while
every proper minor has the property.

\begin{theorem}\label{three}
Each of $C_{11}(1,4)$, $C_{13}(1,5)$ and $C_{15}(1,3)$ has
$\sigma=6$ and is an excluded minor both for $4$-flatness and for
$\sigma\le5$.
\end{theorem}

In particular, the classes defined by $\mu\le5$ and $\sigma\le5$
already differ on a graph all of whose proper minors are $4$-flat.

In Lean, both disproofs reduce to a single parity calculation on $H$.
The final section describes the additional checks for the exact values and the proper minors.
\par\smallskip
\noindent\textit{AI disclosure.} ChatGPT drafted the paper from research notes and generated the Lean proofs and the certificate programs.

\section{The spectral bound}\label{spectral}
The four cyclically consecutive vertices $0,1,2,3$ of $H$ are independent.
After a translation, the corresponding principal block will account
for the entire positive index of any putative matrix of rank at most five.

\begin{lemma}\label{rank}
Let $M$ be a real symmetric matrix indexed by $V(H)$, with negative
entries on edges and zeros on distinct nonadjacent pairs. If $M$ has
exactly one negative eigenvalue, counted with multiplicity, then
$\operatorname{rank} M\ge6$.
\end{lemma}
\begin{proof}
Suppose $\operatorname{rank} M\le5$. We first find four consecutive
positive diagonal entries. For nonadjacent $i\ne j$, columns $i,j$
are independent. Indeed, outside $\{i,j\}$ their supports are distinct
translates of the same four-element set, since no nonzero translation
of $\Z/11\Z$ preserves a proper nonempty subset.
Thus $e_i,e_j$ span a plane modulo $\ker M$. If $M_{ii},M_{jj}\le0$,
the induced form is nonpositive on this plane because $M_{ij}=0$.
This is impossible since the positive subspace has codimension one
in the quotient and hence meets the plane nontrivially.

Consequently the nonpositive diagonal positions form a clique.
The neighbours $4,5,6,7$ of $0$ are independent, so $H$ is triangle-free.
At most two positions are nonpositive, leaving a cyclic run of at
least four positive entries. Translate the run to start at $0$.
Positive diagonal congruence on $S=\{0,1,2,3\}$ gives
\[
 M=\begin{pmatrix}I_4&-B^\top\\-B&D\end{pmatrix},
 \qquad T=V(H)\setminus S=\{4,\ldots,10\}.
\]
The Schur complement $D-BB^\top$ has rank at most one and negative
index one, so equals $-uu^\top$. Row $x_i$ of $B$ is positive on
$[i-7,i-4]\cap S$ and zero elsewhere. For $i<j$ in $T$ with
$j-i\le3$ these supports overlap, and for $j-i\ge4$ we have $D_{ij}<0$.
Thus every off-diagonal entry of $-uu^\top$ is negative.
Choose $u>0$ and rescale position $i\in T$ by $1/u_i$.
In the new blocks $D=BB^\top-J$, where $J$ is all ones. Hence
\begin{equation}\label{dots}
 x_i\cdot x_j=1\qquad(1\le j-i\le3,\quad i,j\in T).
\end{equation}

Since $x_4$ is supported on coordinate $0$, equation~\eqref{dots}
forces $x_5,x_6,x_7$ to agree there. Row $x_{10}$ forces
$x_7,x_8,x_9$ to agree in coordinate $3$.
Taking products with $x_5$ now gives equality in coordinate $1$
for $x_6,x_7$, and taking products with $x_9$ gives equality in
coordinate $2$ for $x_7,x_8$. Thus, with all letters positive,
\[
 x_5=(b,c,0,0),\quad x_6=(b,d,e,0),\quad
 x_7=(b,d,f,g),\quad x_8=(0,h,f,g).
\]
Both $x_5$ and $x_6$ are orthogonal to $x_7-x_8=(b,d-h,0,0)$
by~\eqref{dots}. Hence $b^2=c(h-d)=d(h-d)>0$, so $c=d$.
But then $x_6\cdot x_7=x_5\cdot x_7+ef>1$, contradicting~\eqref{dots}.
\end{proof}

A complete tripartite minor supplies the matching lower bound.
\begin{proof}[Proof of Theorem~\ref{main}]\label{pm}
The invariant $\mu(H)$ is the maximum nullity among matrices as in
Lemma~\ref{rank} satisfying the Strong Arnold Property, namely that
$MX=0$ for a symmetric matrix $X$ supported on distinct nonadjacent
pairs implies $X=0$. Thus $\mu(H)\le11-6=5$.
For the opposite bound take the following branch sets, grouped by parts,
\[
 \{0,2,6,7\}\quad\big|\quad\{1,8\},\{9\},\{10\}
 \quad\big|\quad\{3\},\{4\},\{5\}.
\]
The first set contains the path $6,0,7,2$ and $1\sim8$.
Each vertex $3,4,5$ meets each middle set by the step rule.
The apex set meets $1,9,10,3,4,5$ through $6,2,6,7,0,0$,
respectively. Contracting and deleting excess edges gives $K_{3,3,1}$,
a Petersen family graph. Minor monotonicity and
$\mu(K_{3,3,1})=5$ \cite[Theorem 2.4 and \S4.3]{HLS} give
$\mu(H)\ge5$. Theorem~\ref{three} applied via $x\mapsto3x$ gives
the two topological assertions.
\end{proof}

\section{An odd intersection sum}\label{odd}
To rule out even maps, we select pairs of disks so that the parity of
their total intersection count is independent of the map. Translation
symmetry reduces the selection to seven pairs for each graph.

\begin{observation}\label{criterion}
Let $P$ be a set of unordered pairs of vertex-disjoint simple cycles
of $G$. For a cycle $A$ and an edge $e$ put
\[
 b(A,e)=\#\{B:\{A,B\}\in P,\ e\in E(B)\}.
\]
If every $b(A,e)$ is even and one general position map of $X(G)$
to $\R^4$ gives an odd total number of intersections between paired
disks, then $\sigma(G)>5$.
\end{observation}
\begin{proof}
In the deleted product, take products of disjoint closed cells and
identify the two orders of the factors. Over $\mathbb F_2$ the sum
of the paired disk products has boundary coefficients $b(A,e)\bmod2$
at the disk--edge products, since each disk has its cycle as boundary.
The sum is therefore a $4$-cycle. The intersection sum modulo two is
the evaluation of the van Kampen obstruction on this cycle and is
independent of the map \cite[Appendix B.1]{KT}. An odd evaluation
excludes $\sigma(G)\le5$ by \cite[Proposition 32]{KT}.
\end{proof}

We give the cycles and the arithmetic for evaluating this obstruction.
\begin{lemma}\label{lower}
Each graph of Theorem~\ref{three} has $\sigma>5$.
\end{lemma}
\begin{proof}
In each column read the entries as cyclic tuples in $\Z/n\Z$.
\[
\begin{array}{c|ccc}
 & C_{11}(1,4)&C_{13}(1,5)&C_{15}(1,3)\\\hline
 A_0&(0,1,5,4)&(0,1,6,5)&(0,1,2,3)\\
 A_1&(0,1,8,4)&(0,1,2,7,8)&(0,1,4,3)\\
 A_2&(0,1,2,3,4)&(0,1,9,4,5)&(0,3,6,9,12)\\
 A_3&(0,1,2,6,7)&(0,1,2,3,4,5)&(0,1,4,5,8,9,12)
\end{array}
\]
For each triple $(i,j,t)$ in the corresponding row take all pairs
$\{A_i+u,A_j+t+u\}$ for $u\in\Z/n\Z$, retaining each unordered
pair only once. The union is $P$.
\[
\begin{array}{c|ccccccc}
 n&&&& (i,j,t)\\\hline
11&(0,0,2)&(0,1,2)&(1,1,2)&(0,2,6)&(2,2,5)&(0,3,7)&(3,3,3)\\
13&(0,0,3)&(0,1,2)&(1,1,3)&(0,2,7)&(2,2,2)&(0,3,7)&(3,3,6)\\
15&(0,0,7)&(0,1,7)&(1,1,5)&(1,2,2)&(2,2,1)&(1,3,5)&(3,3,2)
\end{array}
\]
The step rule verifies the cycles, and comparing the two vertex lists
at $u=0$ verifies disjointness. For $n=15$ the triple $(2,2,1)$
gives only three pairs since $A_2+3=A_2$.

Represent each cycle by the lexicographically least rotation of either
orientation, using residues $0,\ldots,n-1$. Triangulate each disk
by coning to a private vertex. Place the graph vertices in numerical
order followed by the cone vertices in lexicographic cycle order on
$(t,t^2,t^3,t^4)$ with increasing $t$, and extend affinely.

Two triangles with six distinct vertices meet exactly when their
vertices alternate. Indeed, for $t_1<\dots<t_6$ the coefficients
$1/\prod_{j\ne i}(t_i-t_j)$ give the unique affine dependence up to
scale by interpolation of monomials of degrees zero through four.
Their signs alternate, and the positive and negative parts, normalised
to mass one, give the two convex combinations at the intersection.
Every five points are affinely independent, so a small general position
perturbation preserves the test.

For each pair order the cycles $A<B$ and write every edge smaller
endpoint first. The two cone vertices come last in order $A,B$.
Thus the number of intersections is
\[
 q(A,B)=\sum_{(x,z)\in E(A)}\ \sum_{(y,w)\in E(B)}
             {\bf1}_{x<y<z<w}.
\]
For example, the first pair for $n=11$ at $u=0$ contributes four,
from either of $(0,4),(1,5)$ against either of $(2,6),(3,7)$.
The full counts are as follows, with $N_r=\#\{(A,e):b(A,e)=r\}$.
\[
\begin{array}{c|rr|rrr|r}
 n&\#\text{disks used}&|P|&N_2&N_4&\sum b(A,e)&\#\{q\text{ odd}\}\\\hline
11&44&77&319&11&682&11\\
13&52&91&442&0&884&13\\
15&48&93&450&0&900&3
\end{array}
\]
To reproduce the table, start all counters at zero. For each distinct
pair $A<B$, increment $b(A,e)$ once for each edge of $B$ and
$b(B,e)$ once for each edge of $A$. Add $|A|+|B|$ to the total
boundary count and $q(A,B)\bmod2$ to the last column.
In each row $2N_2+4N_4$ exhausts the boundary count, and the last
entry is odd. Observation~\ref{criterion} applies in all three cases.
\end{proof}

\newpage\section{Proper minors}\label{minor}
A graph is \emph{$2$-apex} if removing at most two vertices leaves
a planar graph. This property gives a common upper bound for the
proper minors in both problems.

\begin{lemma}\label{apex}
Every proper minor of each graph in Theorem~\ref{three} is $2$-apex.
\end{lemma}
\begin{proof}
Translations reduce edge deletions and contractions to edges
$\{0,j\}$ with $j=1,s$. Write $-j$ for deletion and $/j$ for
contraction, keeping label $0$. The table gives the two vertices
to remove next, a planar rotation system for the remaining graph,
and the number $f$ of face walks.
\[
\begin{array}{cc|ccrc}
 n&\text{operation}&\text{vertices}&\text{rotation code}&|E|&f\\\hline
11&-1&2,4&\mathtt{000000115}&13&6\\
&/1&0,3&\mathtt{00000150}&11&5\\
&-s&1,3&\mathtt{000000151}&13&6\\
&/s&0,2&\mathtt{00000111}&11&5\\\hline
13&-1&5,9&\mathtt{00220110043}&17&8\\
&/1&0,7&\mathtt{0221000440}&15&7\\
&-s&6,12&\mathtt{00221004440}&17&8\\
&/s&0,9&\mathtt{0220110040}&15&7\\\hline
15&-1&3,9&\mathtt{0010500105102}&21&10\\
&/1&0,2&\mathtt{000333333110}&20&10\\
&-s&1,2&\mathtt{0000333333211}&22&11\\
&/s&0,9&\mathtt{010500105001}&19&9
\end{array}
\]
Read one digit per surviving vertex in increasing label order.
At $v$, list all permutations of its neighbours starting with the
least neighbour, in lexicographic order indexed from zero. The digit
selects the cyclic order $\rho_v$ from this list. To check $f$,
start at each unused directed edge and mark successive edges under
$(u,v)\mapsto(v,\rho_v(u))$ until returning to the start.
Each row gives a connected graph (reachable from the least vertex
by following neighbours) with $|V|$ equal to the code length and
$|V|-|E|+f=2$. Thickening the vertices and edges in the indicated
cyclic orders and capping the face walks therefore gives a sphere.

Deleting a vertex can start by deleting an incident edge.
Further minor operations preserve the property since removing the
surviving images of the two apices leaves a minor of the planar
remainder. This covers every proper minor.
\end{proof}

Adding back a single vertex now bounds $\sigma$ on the original graphs.
\begin{proof}[Proof of Theorem~\ref{three}]\label{pt}
A $2$-apex graph is a subgraph of the join of a planar graph with
$K_2$, which is $4$-flat by \cite[Theorem 5.9(ii)]{GW}.
Restricting the embedding to the disks of the subgraph gives
$4$-flatness and hence $\sigma\le5$. By Lemma~\ref{apex} this applies
to every proper minor. Lemma~\ref{lower} excludes both properties
for each original graph $G$.

For any vertex $v$, adding a universal vertex to $G-v$ gives a
supergraph of $G$. Since $G-v$ has at least ten vertices, the
exception for two isolated vertices in the suspension formula
does not apply. By minor monotonicity and the formula
\cite[\S1]{KT}, $\sigma(G)\le\sigma(G-v)+1\le6$.
Together with Lemma~\ref{lower} this proves $\sigma(G)=6$.
\end{proof}

\section*{Hybrid verification}
The formal proof separates the two disproofs from the stronger conclusions
of Theorems~\ref{main} and~\ref{three}. The table lists all certificate
arguments of the indicated Lean declarations in the namespace
\texttt{Circulants}. Here $P$ denotes the intersection parity test,
$D$ the planar drawing test and $E$ the test for rational subdivisions
and embeddings. A subscript $3$ means that the test applies to all
three graphs of Theorem~\ref{three}.
\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
Conclusion & Lean declaration & External inputs\\
\midrule
Lemma~\ref{rank} and $\mu(H)=5$ & \texttt{rankProof}, \texttt{muH} & None\\
Observation~\ref{criterion} & \texttt{criterionChecked} & None\\
Lemma~\ref{lower} & \texttt{lowerChecked} & $P_3$\\
Lemma~\ref{apex} & \texttt{apexProof} & $D_3$\\
Both disproofs & \texttt{bothDisproofs} & $P(H)$\\
Theorem~\ref{main} & \texttt{mainTheorem} & $P(H),D(H)$\\
Theorem~\ref{three} & \texttt{threeTheorem} & $P_3,D_3,E_3$\\
\bottomrule
\end{tabular}
\end{center}

For the two disproofs, Lean proves $\mu(H)=5$ using an explicit integer
matrix for the lower bound. Lean proves that the parity of the intersection sum
is independent of the general position piecewise linear map. In the
original labelling of $H$, the $77$ pairs give $949$ intersections.
Of the nonzero boundary coefficients, $319$ equal two and $11$ equal
four. Thus $P(H)$ alone suffices to exclude both an even map and an
embedding. The proof of \texttt{mainTheorem} uses $D(H)$ for the
upper bound $\sigma(H)\le6$ and bypasses Theorem~\ref{three}.

For the proper minors, the programs enumerate connected partitions
and single-edge deletions. The drawing test gives the $2$-apex property.
Lean proves the bounds on $\sigma$ by constructing maps directly.
Only the proof of $4$-flatness of the proper minors uses $E_3$.
Here the programs check rational subdivisions of the cycle disks
and separation inequalities for their images. Lean proves that
data satisfying these conditions give piecewise linear embeddings.
This argument avoids assuming a general embedding theorem for
$2$-apex graphs.

Lean 4.21.0 checked the displayed implications and their dependencies. The axiom audit found only propositional
extensionality, classical choice and quotient soundness. Six C++17
programs checked the finite data. Their execution, the assembly of the
shared certificates and their correspondence with the Lean predicates
remain outside the kernel. The formalisation uses the disk test at
threshold five and a boundary homotopy description of even degree at
threshold six. The identification of these formulations with the
published definitions of $\sigma$ is external to the formalisation.

The \href{https://github.com/zhouzhichen142857-ops/two-conjectures-colin-de-verdiere/tree/main/Verification}{\textit{verification directory}}
contains the proofs, programs, input data and logs. The command
\texttt{python3 verify.py} runs the audit in the configured Lean
environment. The \href{https://github.com/zhouzhichen142857-ops/two-conjectures-colin-de-verdiere}{\textit{project repository}}
also contains an interactive reader linking each result to its declarations.

\end{document}